\documentclass[11pt]{amsart}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lang}{\mathcal C}
\newcommand{\der}{\mathcal D}
\newcommand{\dist}{d_{\mathrm{Lev}}}
\title[Parity decimation of smooth binary words]{Sharp Parity-Decimation Thresholds and Linear Repair Bounds for Smooth Binary Words}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\begin{document}
\begin{abstract}
For a finite smooth word over the integer alphabet \(\{1,2\}\), consider the two subsequences obtained by retaining the sites of each fixed parity. Both subsequences are differentiable once, but the largest possible length of a smooth stride-two factor is exactly \(31\), and that of a three-times differentiable stride-two factor is exactly \(37\). The largest source lengths for which both parity subsequences are twice, respectively three-times, differentiable are \(39\) and \(30\); the latter is also the sharp bound when both must be smooth. We establish these finite thresholds by exhaustive, independently described generations of the finite smooth language with explicit sharpness witnesses. Factor closure then gives linear lower bounds on the Levenshtein cost of repairing the two originally fixed parity streams. The bounds concern edits after sampling, not edits that can relabel parity in the source word.
\end{abstract}
\maketitle

\section{Introduction}

A finite word over \(\{1,2\}\) is smooth if its successive run-length derivatives remain defined, under the usual convention of discarding boundary singleton runs. These words form the finite language associated with smooth sequences over the alphabet; see Brlek, Dulucq, Ladouceur and Vuillon \cite{brlek} and Cassaigne--Henry \cite{cassaigne}. In particular every finite factor of the classical Kolakoski word is smooth.

Sampling a word at all even or all odd positions is a natural operation for run-length questions, because successive run colours alternate. Smoothness of the source, however, places quite different restrictions on the sampled word than on contiguous factors of the source. The question considered here is how long such a fixed stride-two sample can retain prescribed derivative regularity.

The distinction between fixed sampling and freely chosen subsequences is important. In particular, Kilpatrick \cite{kilpatrick} studies when smooth words can be partitioned into two equal subsequences. Zwierzy\'nski \cite[Section~9]{zwierzynski} investigates local edits and deletion distances relative to the shuffle-square property of the original word, with the two supports chosen freely. Our subsequences are instead fixed by the original parity of their indices. We give exact finite thresholds for their regularity, together with linear lower bounds for the cost of repairing them after sampling.

\section{Definitions and the sharp bounds}

A finite word \(w\) over \(\{1,2\}\) is \emph{differentiable} if every maximal constant run has length \(1\) or \(2\). Its derivative \(\der(w)\) is the word of run lengths after discarding a singleton at either endpoint, counting the same singleton only once when it is the sole run. Set \(\der(\varnothing)=\varnothing\). For \(k\ge1\), let \(\lang^k\) consist of finite words for which \(k\) successive derivatives are defined, and put \(\lang^\infty=\bigcap_k\lang^k\). We call the elements of \(\lang^\infty\) smooth.

For a word \(w=w_0\cdots w_{N-1}\), write \(P_b(w)=w_b w_{b+2}\cdots\) for \(b=0,1\), with the empty word if \(b\ge N\). A \emph{stride-two block} is a contiguous subword of one of these two subsequences. A block of \(m\) sampled letters spans \(2m-1\) original sites.

\begin{theorem}[Sharp finite thresholds]\label{thm:threshold}
Among all finite smooth binary source words, the following statements hold:
\begin{enumerate}
\item For every such source, both parity subsequences are in \(\lang^1\).
\item The maximum length of a stride-two block in \(\lang^4\) is \(31\), and the maximum under \(\lang^\infty\) is also \(31\).
\item The maximum length of a stride-two block in \(\lang^3\) is \(37\).
\item The maximum source length for which both parity subsequences are in \(\lang^2\) is \(39\).
\item The maximum source length for which both parity subsequences are in \(\lang^3\) is \(30\); the same maximum holds for \(\lang^4\) and \(\lang^\infty\).
\end{enumerate}
All the maxima are attained by finite smooth sources.
\end{theorem}

Let \(\dist(x,\lang^k)\) mean the minimum ordinary Levenshtein distance from \(x\) to a word of \(\lang^k\), including the empty target. Insertions, deletions and substitutions each have cost one. Define \(L_b=|P_b(w)|\).

\begin{theorem}[Repair bounds]\label{thm:edit}
For a finite smooth source \(w\) of length \(N\), and each \(b=0,1\),
\begin{align*}
 \dist(P_b(w),\lang^3)&\ge \lfloor L_b/38\rfloor,\\
 \dist(P_b(w),\lang^4)&\ge \lfloor L_b/32\rfloor,\\
 \dist(P_b(w),\lang^\infty)&\ge \lfloor L_b/32\rfloor.
\end{align*}
For the sum of the two independently repaired fixed parity streams,
\begin{align*}
 \sum_{b=0}^1\dist(P_b(w),\lang^2)&\ge\lfloor N/40\rfloor,\\
 \sum_{b=0}^1\dist(P_b(w),\lang^3)&\ge\lfloor N/31\rfloor.
\end{align*}
The latter lower bound also holds with \(\lang^4\) or \(\lang^\infty\) in place of \(\lang^3\).
\end{theorem}
The finite length thresholds in Theorem~\ref{thm:threshold} are sharp. We do not assert that the asymptotic edit constants in Theorem~\ref{thm:edit} are sharp.

\section{Factor closure and one-step regularity}

\begin{lemma}[Factor closure]\label{lem:factor}
If \(v\) is a contiguous factor of \(w\in\lang^1\), then \(v\in\lang^1\) and \(\der(v)\) is a contiguous factor of \(\der(w)\), possibly empty. Consequently all the classes \(\lang^k\) and \(\lang^\infty\) are factorial.
\end{lemma}
\begin{proof}
Every retained interior run of \(v\) is a full run of \(w\). An endpoint run of \(v\) is retained only if it has length two. It is then a full length-two run of \(w\), and is retained in \(\der(w)\) as well. All other endpoint runs of \(v\) are discarded. The retained run lengths are therefore a consecutive block of those retained in \(\der(w)\). The conclusion follows by iterating this observation.
\end{proof}
The derivative strictly shortens every nonempty differentiable word: if there is any double run this follows from its length, and otherwise at least one boundary singleton is discarded. Thus finite smoothness is equivalent to eventual reduction to the empty word with all intermediate derivatives defined.

\begin{lemma}\label{lem:one}
For a finite smooth word \(w\), each \(P_b(w)\) lies in \(\lang^1\).
\end{lemma}
\begin{proof}
If a sampled subsequence had three consecutive copies of a letter \(a\), their five-site span in \(w\) would be \(a x a y a\). If \(x=a\) or \(y=a\), \(w\) contains a triple run. Otherwise the factor is alternating, and its derivative, after dropping the two boundary singletons, is \(111\), whose derivative is undefined. Both possibilities contradict smoothness by Lemma~\ref{lem:factor}. Hence the sampled subsequence has no triple run.
\end{proof}

\section{Exhaustive finite classification}\label{sec:finite}

We describe two finite generations which give precisely the smooth language through the required lengths. Let \(\mathcal S_n=\{w\in\lang^\infty:|w|=n\}\).
The \emph{extension recurrence} starts with \(\mathcal S_0=\{\varnothing\}\), and for each \(w\in\mathcal S_{n-1}\) retains those of \(w1,w2\) whose successive derivatives reach the empty word. This is exhaustive by Lemma~\ref{lem:factor}; the membership test terminates by strict shortening.

Independently, the \emph{primitive recurrence} starts with the empty word and proceeds by increasing source length. For a nonempty shorter smooth word \(u\), all possible full run lists of a word with derivative \(u\) are
\begin{equation}\label{eq:primitive}
 e\,u\,f,\qquad e,f\in\{\varnothing,1\},
\end{equation}
where omission of \(e\) is allowed only if \(u\) begins with \(2\), and omission of \(f\) only if \(u\) ends with \(2\). Decode each such run list in each of the two alternating letter colours. For empty \(u\), the possible nonempty full run lists are \(1\) and \(11\). Include a decoded word only at its resulting length. In these constructions the endpoint tests in \eqref{eq:primitive} are necessary and sufficient for its derivative to be exactly \(u\). Since this derivative is shorter than the source, induction proves completeness of the primitive recurrence independently of extension.

For \(k=2,3,4,\infty\) and a source length \(n\), define
\[
 T_k(n)=(N_{k,0}(n),N_{k,1}(n),N_{k,01}(n)),
\]
where the entries count the words in \(\mathcal S_n\) with the specified parity sample in \(\lang^k\), or both samples in \(\lang^k\). Both recurrences agree at every source length from zero to \(76\). The table lists the exact counts needed for the upper bounds and representative adjacent lengths. Each count is obtained by applying the derivative definition directly to the two samples of every generated word.
\begin{center}
\small
\begin{tabular}{r|r|rrrr}
\(n\)&\(|\mathcal S_n|\)& \(T_2(n)\)&\(T_3(n)\)&\(T_4(n)\)&\(T_\infty(n)\)\\\hline
30&654&348,348,54&156,156,2&156,156,2&156,156,2\\
31&718&358,392,52&144,176,0&132,176,0&132,176,0\\
62&3982&950,950,0&32,32,0&4,4,0&4,4,0\\
63&4134&934,1004,0&24,32,0&0,4,0&0,4,0\\
64&4302&976,976,0&24,24,0&0,0,0&0,0,0\\
74&6590&1152,1152,0&4,4,0&0,0,0&0,0,0\\
75&6846&1146,1196,0&0,4,0&0,0,0&0,0,0\\
76&7102&1190,1190,0&0,0,0&0,0,0&0,0,0
\end{tabular}
\end{center}
At source length \(40\) there are \(1302\) smooth words and \(N_{2,01}(40)=0\); at length \(39\) the joint count is \(8\). At \(n=63\) every parity-zero sample of length \(32\) fails at the second, third or fourth derivative, with respective counts \(3200,910,24\). The two recurrences and the terminal derivative tests specified above determine the finite classification, so the counts do not rely on assumptions about the language of any particular infinite smooth sequence.

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:threshold}]
A length-\(32\) stride-two block is the parity-zero sample of its closed length-\(63\) span. The latter is smooth by factor closure. The count \(N_{4,0}(63)=0\) rules out membership in \(\lang^4\), and thus also in \(\lang^\infty\). Longer blocks cannot belong to these classes because they contain a length-\(32\) factor. In the same way, \(N_{3,0}(75)=0\) excludes length-\(38\) stride-two blocks in \(\lang^3\), and all longer ones. This uses the closed source span \(2m-1\), not an extra endpoint letter.

If both parity streams of a smooth source of length at least \(40\) were in \(\lang^2\), those of a length-\(40\) source factor would be in \(\lang^2\) by Lemma~\ref{lem:factor} applied to each stream. This contradicts \(N_{2,01}(40)=0\). Likewise the zero joint count in \(\lang^3\) at \(n=31\) excludes all sources of length at least \(31\) with both streams in that class; it also excludes both streams in any smaller class \(\lang^4\) or \(\lang^\infty\). Lemma~\ref{lem:one} supplies the first assertion.
\end{proof}

\begin{proof}[Sharpness]
Here are explicit sources realizing the four length bounds. The complete sampled words and their lengths are supplied to make each witness directly testable. All numbers below are concatenated letters; spaces are not letters. Derivation using the stated finite rule reduces each source to the empty word and confirms the reported membership.
\begin{itemize}
\item A smooth source of length \(61\), with a smooth parity-zero sample of length \(31\):
\begin{quote}\small\ttfamily
2112212112122112112212212112122112112122122112112212112122112\\
sample: 2122112112122112112212112112212
\end{quote}
\item A smooth source of length \(74\); take its prefix of length \(73\), whose parity-zero sample has length \(37\) and belongs to \(\lang^3\):
\begin{quote}\scriptsize\ttfamily
22121121122121121221121122122121121221121121221221121122121121221121121221\\
sample: 2112122112112122112112212112112212112
\end{quote}
\item A smooth source of length \(39\) with both samples in \(\lang^2\):
\begin{quote}\small\ttfamily
212212112112212112122112112122122112112\\
sample 0: 22112122112112212112\\
sample 1: 1221121122121122121
\end{quote}
\item A smooth source of length \(30\) with both samples smooth:
\begin{quote}\small\ttfamily
211212212211212212112212212112\\
sample 0: 211221221121221\\
sample 1: 122121122122112
\end{quote}
\end{itemize}
For clarity, the fourth-derivative cutoff at sample length \(32\) does not imply third-derivative failure. The following length-\(63\) source has a parity-zero sample whose fourth derivative is the first undefined one:
\begin{quote}\small\ttfamily
112112212112122112112212212112112212112122122112112212112122112\\
sample: 12122112112122112112212112112212\\
D sample: 11221211221221121221\\
D2 sample: 221122122112\\
D3 sample: 222122
\end{quote}
Here \(\der^3\) contains a triple run. The samples and derivative tests establish all the claimed attainments.
\end{proof}

\section{Edit distance to a factorial language}\label{sec:edit}

We isolate the simple step that converts the finite obstructions into lower bounds for arbitrary order-preserving alignments.

\begin{lemma}[Disjoint forbidden factors]\label{lem:edit}
Let \(X\) be a nonempty factorial finite-word language. If a word \(v\) contains \(r\) mutually disjoint contiguous factors that are not in \(X\), then \(\dist(v,X)\ge r\).
\end{lemma}
\begin{proof}
Fix any alignment from \(v\) to a word of \(X\). A forbidden factor must contain a deleted or substituted original letter, or an insertion in one of its internal gaps. Otherwise it survives verbatim and contiguously as a factor of the target, contradicting factoriality. A deletion or substitution of an original letter can charge at most one of the disjoint factors. In an alignment, an insertion in an internal gap can likewise charge at most one; an insertion at a boundary shared by two adjacent factors does not disrupt either verbatim block. Thus the alignment costs at least \(r\). Taking the minimum proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edit}]
Partition a fixed stream of length \(L_b\) into \(\lfloor L_b/32\rfloor\) disjoint length-\(32\) blocks and a possible shorter remainder. Each block is forbidden in \(\lang^4\) and hence \(\lang^\infty\) by Theorem~\ref{thm:threshold}. Lemma~\ref{lem:edit} gives the asserted lower bounds. Using length-\(38\) blocks proves the \(\lang^3\) bound.

For simultaneous repairs to \(\lang^2\), partition the source into \(\lfloor N/40\rfloor\) complete length-\(40\) factors. Within each factor at least one of the two parity blocks is forbidden in \(\lang^2\). Choose one such block per factor. In each of the two originally fixed streams the chosen blocks that belong to that stream are mutually disjoint and contiguous. Apply Lemma~\ref{lem:edit} in each stream separately and add the two lower bounds. The result is at least the total number of chosen blocks, which is \(\lfloor N/40\rfloor\). For repairs to \(\lang^3\) use length-\(31\) factors instead. If a source factor begins at an odd site, its local parity labels are exchanged relative to the full source; this merely changes which full stream receives its marked block. Disjointness and contiguity are unchanged. The same argument gives the bound for \(\lang^4\) and smooth targets.
\end{proof}

\section{A limitation for density arguments}

The repair bounds concern order-preserving alignments of the two fixed streams, after extraction. They do not lower-bound the number of arbitrary edits of the raw source, where an insertion or deletion can relabel the parity of subsequent original sites. Nor do they obstruct an arbitrary rearrangement constrained only by letter counts.

They do, however, rule out one possible form of density self-improvement. To explain this, write \(d(v)=2|v|_2-|v|\), and let
\[
 \delta=\limsup_{n\to\infty}\ 
       \max_{v\in\mathcal S_n}\frac{|d(v)|}{n}.
\]
Suppose hypothetically that for every sufficiently long smooth \(w\), both fixed parity streams could be repaired to smooth words using uniformly \(o(|w|)\) edits. Each edit changes \(d\) by at most two and the length by at most one. Hence each sample would have discrepancy of absolute value at most \((\delta+o(1))|w|/2+o(|w|)\). Since
\[
 \sum_j(-1)^jw_j
 =\frac32\bigl(|P_0(w)|-|P_1(w)|\bigr)
 +\frac12\bigl(d(P_0(w))-d(P_1(w))\bigr),
\]
the alternating numerical sum would have absolute value at most \((\delta/2+o(1))|w|\). If \(W\) is any long smooth word and \(w=\der(W)\), its signed discrepancy is, up to sign and an error of at most two, this alternating numerical sum of \(w\). The omitted boundary singleton runs account for the error. Moreover \(|w|\le |W|\) and \(|w|\to\infty\) as \(|W|\to\infty\), since all runs have length at most two. Taking the limiting upper bound would yield \(\delta\le\delta/2\) and therefore \(\delta=0\).

The premise of this argument is false: Theorem~\ref{thm:edit} gives a linear obstruction to precisely these fixed-stream repairs, even to the weaker differentiability classes. This does not imply that the uniform frequency statement itself is false, nor does it settle the frequency of the initialized Kolakoski sequence.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}